\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=16.0cm,textheight=24.8cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Endpoints of the conformal Assouad spectrum},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Conformal dimension, Assouad spectrum, quasisymmetric maps, metric spaces}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Endpoints of the conformal Assouad spectrum]{Endpoints of the conformal Assouad spectrum}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\Bdim}{\overline{\dim}_{\mathrm B}}
\newcommand{\Lend}{\mathscr L}
\newcommand{\Qend}{\mathscr Q}
\newcommand{\cdA}{\operatorname{Cdim}_{\mathrm A}}
\begin{document}
\begin{abstract}
For the upper Assouad spectrum on totally bounded metric spaces, the limit of the conformal spectrum at one need not equal the conformal quasi-Assouad dimension; the reciprocal sequence with its limit point has endpoints $(0,1)$. We give a characterization of endpoint equality using finite comparisons in the original metric and prove that conformal quasi-Assouad dimension below one is zero. The endpoint pairs are precisely $0\le L\le Q\le\infty$ with neither coordinate in $(0,1)$, with every pair of finite endpoints realized by a compact doubling space.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
\enlargethispage{3pt}
The Assouad dimension measures the largest local scaling exponent. The Assouad spectrum was introduced by Fraser and Yu \cite{FY} to retain information about the relative sizes of the two covering scales. The quasi-Assouad dimension of L\"u and Xi \cite{LX} describes the endpoint obtained when the permitted scales approach each other in a prescribed logarithmic sense. In the conformal versions, the underlying metric may vary within its quasisymmetric class. This separates intrinsic obstructions from artifacts of the chosen metric.

For the endpoint considered here two operations need not commute: choosing a metric for each spectrum parameter, and taking the endpoint for a single metric before optimizing. A characterization of the equality must therefore record the simultaneous constraints on the metrics, not merely estimate the dimension of a sequence of separate images. We develop such a test, together with explicit examples and restrictions on the possible endpoint values. The realization of every admissible pair quantifies that failure, even without doubling.

Let $(X,d)$ be a totally bounded metric space, not necessarily complete or doubling. Following the Assouad spectrum of Fraser and Yu \cite{FY}, we use the upper-spectrum convention of \cite[Section~2]{FT}: for $0<\theta<1$, the value $\dim_{\mathrm A}^{\theta}X$ is the infimum of $s\ge0$ for which a constant $C$ satisfies
\begin{equation}\label{spectrum}
 N_r(B(x,R)\cap X)\le C(R/r)^s\qquad
 (x\in X,\ 0<r\le R^{1/\theta}\le R\le1).
\end{equation}
We use radius-$r$ balls and allow closed balls; diameter covers or open balls yield the same exponents up to fixed rescalings of the parameters. Write $\dim_{\mathrm{qA}}X=\lim_{\theta\uparrow1}\dim_{\mathrm A}^\theta X$ for the quasi-Assouad dimension \cite{LX,FT}. The upper spectrum is increasing in $\theta$ because its admissible range of inner scales increases; the limit may be infinite. For a dimension functional $D$, write $\operatorname{Cdim}_{D}X$ for its infimum among quasisymmetric images of $X$ into arbitrary metric spaces. In particular define
\[
 \Lend(X)=\lim_{\theta\uparrow1}\cdA^\theta X,
 \qquad
 \Qend(X)=\operatorname{Cdim}_{\mathrm{qA}}X .
\]
A quasisymmetric homeomorphism onto its image satisfies the ratio inequality
\[
 \frac{d_Y(f(x),f(y))}{d_Y(f(x),f(z))}
 \le \eta\left(\frac{d(x,y)}{d(x,z)}\right)
\]
for distinct points and an increasing homeomorphism $\eta$ of $[0,\infty)$ onto itself. The inequality $\Lend\le\Qend$ follows by taking the infimum of the spectrum bound for each fixed image and then the supremum over $\theta$. Both dimensions are invariant under multiplication of the metric by a fixed positive constant. Indeed, rescaling the metric alters the condition $r\le R^{1/\theta}$ by a constant factor, which can be absorbed by enlarging the outer radius by a fixed factor for small outer radii. Outer radii bounded below can be handled by a finite cover by balls of a fixed smaller radius and the inequality at that radius for small inner scales. The remaining inner scales require only a fixed finite cover. This argument applies to the inverse rescaling as well.

Fraser and Tyson \cite[Question 8.1]{FT} ask for a characterization of those spaces for which $\Lend(X)=\Qend(X)$. In their discussion of the endpoint, they explicitly distinguish vanishing of all fixed conformal spectra from vanishing of their conformal quasi-Assouad infimum; the quasisymmetry controls of different images may not be uniform in the spectrum parameter. Their Theorem 1.2 and Section 6 give vanishing for each fixed spectrum under appropriate hypotheses. Their equation (2.3) and Kovalev's theorem \cite{Kov,FT} give the corresponding upper-box vanishing implication. We develop a criterion that uses only the original finite distance comparisons and a separate zero-value theorem for the quasi-Assouad dimension, with no doubling hypothesis.

\begin{theorem}\label{pairs-main}
The endpoint equality fails in general. In particular
\[
 X_0=\{0\}\cup\{1/j:j\in\mathbb N\}
 \quad\text{has}\quad \Lend(X_0)=0,\quad \Qend(X_0)=1.
\]
The complete range of endpoint pairs on totally bounded metric spaces is
\[
 \bigl\{(L,Q):0\le L\le Q\le\infty,\ L,Q\notin(0,1)\bigr\}.
\]
Each pair with both coordinates finite is attained on a compact doubling metric space; the remaining pairs have compact realizations.
\end{theorem}

\begin{theorem}\label{gap-main}
If a totally bounded metric space $X$ satisfies $\dim_{\mathrm{qA}}X<1$, then $\Qend(X)=0$. In particular $0<\Qend(X)<1$ is impossible.
\end{theorem}

The endpoint-equality criterion is stated in Theorem~\ref{criterion}. Integer labels represent dyadic scales, linear inequalities test metric compatibility, and finite counts test spectral bounds. For a fixed finite set, the test is decidable from the requisite exact original-distance comparisons and specified control values; on an infinite space the criterion quantifies over all finite subsets containing the anchors.

Section~\ref{sec:criterion} proves the finite criterion and constructs a common metric by compactness. Sections~\ref{sec:potential} and~\ref{sec:path} establish the zero-value theorem using a weighted path metric and local net counts. Sections~\ref{sec:rows} and~\ref{sec:pairs} prove the horizontal-row bounds and realize all endpoint pairs.

\section{A criterion expressed in the original metric}\label{sec:criterion}
Assume $X$ has at least two points and fix distinct anchors $o,z$. The empty and one-point cases have both endpoints zero. Take a nondecreasing integer-valued function $g:\mathbb Z\to\mathbb Z$ such that
\[
 g(i)\ge i,\qquad \lim_{i\to-\infty}g(i)=-\infty.
\]
Fix a positive rational $s$ and a function $h:\mathbb N_0\to\mathbb N$. Define $\mathcal T(s,g,h)$ to mean that every finite set $E\subset X$ containing the anchors admits a labeling of its unordered pairs of distinct points by integers $a(x,y)$, with $a(o,z)=0$ and $a(x,x)=+\infty$, satisfying the following two conditions.

\medskip\noindent\textbf{Cost condition.}
The initial cost of a distinct pair $xy$ is $2^{-a(x,y)}$. We allow two rules for obtaining a new upper bound on a pair cost:
\begin{enumerate}
\item costs available for $xu$ and $uy$ may be added to obtain one for $xy$;
\item if $d(x,y)\le2^i d(x,u)$, an available cost for $xu$ may be multiplied by $2^{g(i)}$ to obtain one for $xy$.
\end{enumerate}
All pairs used by the rules are between distinct endpoints, and the order of the endpoints can be reversed. No finite derivation may produce for $xy$ a cost strictly smaller than $2^{-a(x,y)-1}$.

\medskip\noindent\textbf{Counting condition.}
For every $x\in E$, every integer $j\ge0$ and every integer $l\ge h(j)$, if $P\subset E$ satisfies
\[
 a(x,y)\ge j\ (y\in P),\qquad a(y,y')<j+l\ (y\ne y'\in P),
\]
then $|P|\le2^{sl}$.

\begin{theorem}[Endpoint criterion]\label{criterion}
For $X$ with at least two points, $\Lend(X)=\Qend(X)$ if and only if for every pair of positive rationals $0<t<s$ the following implication holds.

If for each integer $m\ge1$ there are a control sequence $g_m$ and a positive integer $A_m$ with
\[
 \mathcal T(t,g_m,j\mapsto A_m+\lceil j/m\rceil),
\]
then there exist one control sequence $g$ and a nondecreasing positive integer function $h$ with $h(j)=o(j)$ such that $\mathcal T(s,g,h)$ holds.
\end{theorem}

\subsection{Reduction to a finite linear system}
For a fixed finite set $E$ and fixed $s,g,h$, it suffices to enumerate finitely many labels. The finite set $E$ contains the distinct anchors, so its positive distances have a positive minimum and finite maximum. Let $I\ge0$ be an integer for which their ratio is at most $2^I$. Any two distinct unordered edges are linked by at most two replacements sharing an endpoint: if their endpoints are disjoint, pass through an intermediate edge joining one endpoint of each. At each replacement the ratio of original distances is at most $2^I$; since $g(I)\ge I\ge0$, at most two replacements multiply a cost by at most $2^{2g(I)}$. Hence from the anchor edge one can derive a cost at most $2^{2g(I)}$ for any edge, and conversely from any edge one obtains an anchor cost at most $2^{2g(I)}2^{-a(x,y)}$. By the lower bound imposed by the cost condition on the derived edges,
\[
 2^{-a(x,y)-1}\le2^{2g(I)},\qquad
 \frac12\le2^{2g(I)}2^{-a(x,y)} .
\]
Thus $|a(x,y)|\le2g(I)+1$. The finite counting condition only needs $j$ at most the largest label (otherwise a permissible set contains at most its center), and $sl<\log_2|E|$ (otherwise the bound holds automatically).

For each fixed labeling, cost feasibility is equivalent to feasibility of the finite rational linear system with one real variable $D_{xy}$ per distinct unordered pair:
\begin{equation}\label{eq:cost-lp}
\begin{aligned}
 2^{-a(x,y)-1}&\le D_{xy}\le2^{-a(x,y)} && (x\ne y),\\
 D_{xy}&\le D_{xu}+D_{uy} && (x,y,u\text{ distinct}),\\
 D_{xy}&\le2^{g(i)}D_{xu} && (x,y,u\text{ distinct},\ d(x,y)\le2^i d(x,u)).
\end{aligned}
\end{equation}
For the last line use the least integer $i\in\mathbb Z$ satisfying the distance comparison for each ordered triple; negative $i$ are included and monotonicity of $g$ makes this the strongest constraint. The repeated-point metric inequalities are automatic on setting $D_{xx}=0$. The coefficients and right sides are rational. If this system has a solution, every derivable cost is an upper bound for the corresponding variable, by induction on derivations, and is therefore at least the required lower cost. Conversely let $D_{xy}$ be the infimum of all its finite derivable costs. The absence of violations gives the first inequalities; approximating each infimum by a sequence of finite costs and performing the indicated rule gives the remaining inequalities. Thus \eqref{eq:cost-lp} captures the cost condition exactly. Together with the finite label and counting bounds, the test reduces to finitely many rational linear systems and comparisons given the requisite values of $g,h$ and the original distances.

\subsection{Passage from finite labelings to a common metric}
Suppose $\mathcal T(s,g,h)$ holds. Each edge of the whole space has a finite allowable label set, obtained by applying the preceding bound to the edge and anchor endpoints only. The product of these finite discrete sets is compact. For each finite derivation involving some edges, the condition that its cost not violate the required inequality is closed in the product; it depends only on finitely many coordinates. The same is true for every prohibited finite set in the counting condition and for the anchor normalization. Every finite collection of such conditions involves finitely many points; extend those points by the anchors and use the assumed labeling on this set. Its coordinates satisfy the edge-specific bounds since restricting a labeling preserves all the conditions; coordinates outside this finite set can be chosen arbitrarily from their respective nonempty finite label sets. The finite intersection property now yields a simultaneous labeling on $X$.

Let $\rho(x,y)$ be the infimum of the finite derivable costs in the whole labeled space and put $\rho(x,x)=0$. Since any derivation involves only finitely many points, the cost condition yields
\begin{equation}\label{comparability}
 2^{-a(x,y)-1}\le\rho(x,y)\le2^{-a(x,y)}\qquad(x\ne y).
\end{equation}
Joining two finite derivations whose costs approach their infima gives the triangle inequality, and using the second rule gives
\[
 \rho(x,y)\le2^{g(i)}\rho(x,u)\quad\text{whenever }d(x,y)\le2^i d(x,u).
\]
For instance choose $\eta$ by prescribing $\eta(2^{i-1})=2^{g(i)}+2^i$, interpolating linearly and setting $\eta(0)=0$. These values increase strictly, tend to zero on the left and to infinity on the right. If $2^{i-1}<d(x,y)/d(x,u)\le2^i$, this gives the quasisymmetry inequality. Thus $\rho$ is a metric with a uniformly controlled identity map from the original space.

We verify that $(X,\rho)$ is totally bounded and that the identity map is a homeomorphism. The anchor distance is between $1/2$ and $1$. The original metric has bounded diameter. Quasisymmetry at $o$ with the reference point $z$ therefore bounds every distance $\rho(o,x)$ by a finite constant, and the triangle inequality gives a uniform bound on the new diameter. For each $x$, at least one of $o,z$ is at original distance at least $d(o,z)/2$ from $x$. Applying the ratio inequality at $x$ to a nearby point $y$ and that anchor proves uniform continuity of $\mathrm{id}:(X,d)\to(X,\rho)$. Total boundedness follows. Conversely the inverse of a quasisymmetric ratio control has the control $t\mapsto1/\eta^{-1}(1/t)$ for $t>0$ (extend by zero at zero), obtained by applying the original inequality with the two comparison points exchanged. At least one anchor is at new distance at least $1/4$ from $x$; the same comparison gives uniform continuity of the inverse.

\subsection{Quantitative covering bounds}
If $h(j)\le A+\lceil j/m\rceil$ for an integer $m\ge1$ and fixed $A$, we claim
\begin{equation}\label{forwardlab}
 \dim_{\mathrm A}^{m/(m+1)}(X,\rho)\le s .
\end{equation}
For $R\le1/2$ and $r\le R^{1+1/m}$ take
\[
 j=\lfloor\log_2(1/R)\rfloor-1,\quad
 k=\lceil\log_2(1/r)\rceil+3+A,\quad l=k-j.
\]
The lower inequality in \eqref{comparability} shows $a(x,y)\ge j$ for $y\in B_\rho(x,R)$. For an $r/3$-separated subset in this ball the upper inequality implies $a(y,y')\le\log_2(3/r)<k$ for distinct points. Moreover $l\ge A+\lceil j/m\rceil$, using the relation between the logarithms of $R,r$. Hence the counting condition bounds its cardinality by $2^{sl}\le C_{s,A}(R/r)^s$. A maximal separated set exists and is finite by total boundedness, and its $r/3$ balls cover. For $R>1/2$ we cover the whole new space by finitely many balls of radius $1/2$ and use the same small-inner-radius estimates; larger inner radii have a uniform covering bound. This proves \eqref{forwardlab}. If $h(j)=o(j)$, for each $m$ a constant $A_m$ exists so that this linear bound holds. Consequently the reconstructed metric has $\dim_{\mathrm{qA}}\le s$.

Conversely suppose a quasisymmetric image with pullback metric $\rho$ has $\dim_{\mathrm A}^{m/(m+1)}(X,\rho)<s$. Normalize $\rho(o,z)=1$ and put
\[
 a(x,y)=\lfloor-\log_2\rho(x,y)\rfloor,\qquad
 g(i)=\max\{i,\lceil\log_2\eta(2^i)\rceil\}.
\]
This control satisfies all required conditions. The actual distance is a lower bound for any derivable cost by induction, so \eqref{comparability} gives the cost condition. In the counting test all points lie in $B_\rho(x,2^{-j})$, and for distinct $y,y'$ in the set the integer inequality $a(y,y')<j+l$ gives $\rho(y,y')\ge2^{-j-l}$. Choose $s'$ strictly between the given spectrum dimension and $s$. For $l\ge\lceil j/m\rceil$, the spectrum estimate with inner radius $2^{-j-l}/3$ bounds the number of such separated points by $C_m2^{s'l}$; constants in this bound absorb switching between open and closed balls and the finitely many large-scale cases. Increasing $l$ by a fixed positive threshold $A_m$ makes $C_m2^{s'l}\le2^{sl}$, proving the counting condition. Thus $\mathcal T(s,g,j\mapsto A_m+\lceil j/m\rceil)$ holds.

If the same image has $\dim_{\mathrm{qA}}<s$, the labels and control just defined are common for all $m$, each with a constant $A_m$. Then
\[
 h(j)=\min_{m\ge1}\{A_m+\lceil j/m\rceil\}
\]
is a positive-integer nondecreasing function equal to $o(j)$: for each fixed $m$ its limsup divided by $j$ is at most $1/m$. The minimum exists since the values are nonempty positive integers. At every $j$ use a minimizing $m$ in the counting condition. This gives $\mathcal T(s,g,h)$.

The preceding arguments show that $\Lend(X)$ is precisely the infimum of the positive rational $t$ for which the premise of the theorem holds, and $\Qend(X)$ the infimum of the positive rational $s$ for which its conclusion holds (using the strict inequalities in the converse and $\le$ in the forward estimates). In the first assertion the values at $m/(m+1)$ exhaust the endpoint by monotonicity. An empty family of candidate rational exponents has infimum $+\infty$. If $\Lend=\Qend$, any premise exponent $t$ satisfies $\Qend\le t<s$, so a conclusion labeling exists. If $\Lend<\Qend$, choose positive rationals $\Lend<t<s<\Qend$, which is possible also when the first endpoint is zero or the second is infinite. The premise then holds but the conclusion cannot. This completes the proof of Theorem~\ref{criterion}.

\section{Local net potentials below dimension one}\label{sec:potential}
To prove Theorem~\ref{gap-main}, normalize the diameter of a nonempty space to be at most one. The finite or one-point cases already have dimension zero. The construction also recovers the upper-box zero-value implication \cite{Kov,FT}, so begin with $\Bdim X<1$. Choose
\[
 \Bdim X<u<\sigma<1,\qquad 0<\gamma<1-\sigma,
\]
and let $\lambda>0$ be arbitrary. For the quasi-Assouad assertion assume the stronger condition $\dim_{\mathrm{qA}}X<u$. Let $b$ be a sufficiently large integer to be fixed in Section~\ref{sec:path}, set $h_j=b^{-j}$ for $j\ge0$, and take a finite maximal $h_j$-separated set $N_j$ in $X$. Total boundedness ensures its existence, and maximality gives an $h_j$-ball cover of $X$. The upper box hypothesis gives $|N_k|\le C b^{uk}$ for all $k$. Define
\begin{equation}\label{potential}
 P_j(x)=\sum_{k\ge j}b^{-\sigma(k-j)}
               \sum_{z\in N_k}\exp(-d(x,z)/h_j).
\end{equation}
This is finite because $\sigma>u$. The $j$-scale cover contains some center within $h_j$ of any $x$, so $P_j(x)\ge e^{-1}$. Also $h_{j+1}<h_j$ and the $k$-weights are increased by $b^\sigma$ when the starting index increases from $j$ to $j+1$, giving $P_{j+1}(x)\le b^\sigma P_j(x)$. For every $z$ the triangle inequality shows that the factor $\exp(-d(x,z)/h_j)$ changes by at most a multiplicative factor $e^{d(x,y)/h_j}$ when replacing $x$ by $y$. Thus
\begin{equation}\label{potentialcomp}
 P_j\ge e^{-1},\qquad P_{j+1}\le b^tP_j,\qquad
 |\log P_j(x)-\log P_j(y)|\le d(x,y)/h_j.
\end{equation}

\begin{lemma}[Local potential bound]\label{localpotential}
If $\dim_{\mathrm{qA}}X<u$, then for every $\epsilon>0$ there is a finite $C_\epsilon$ such that, for every $j$ and $x\in X$,
\[
 P_j(x)\le C_\epsilon e^{\epsilon j}.
\]
More precisely, for $k\ge j$ and $m\ge1$,
\begin{equation}\label{localnet}
 |N_k\cap B(x,mh_j)|\le C_\epsilon e^{\epsilon j}m^u b^{u(k-j)} .
\end{equation}
\end{lemma}
\begin{proof}
Fix $\epsilon>0$ and choose $\alpha>0$ so small that $u\alpha\log b\le\epsilon$. The spectral exponent at $\theta=1/(1+\alpha)$ is strictly smaller than $u$, so the bound \eqref{spectrum} holds with exponent $u$ and some constant depending on $\alpha$. Put $R=mh_j$. For $R\le1$ use an inner radius
\[
 r_*=\tfrac13\min(h_k,R^{1+\alpha}).
\]
Since $r_*\le h_k/3$, every radius-$r_*$ ball has diameter at most $2h_k/3<h_k$ and contains at most one point of the $h_k$-separated set $N_k$. Also $0<r_*\le R^{1+\alpha}\le R\le1$, including $R=1$. Thus the spectrum estimate at $\theta=1/(1+\alpha)$ bounds the intersection count by
\[
 C\max\{(R/h_k)^u,R^{-u\alpha}\}
 \le C\bigl(m^u b^{u(k-j)}+b^{u\alpha j}\bigr).
\]
The constant absorbs $3^u$ from $R/r_*$. Since $R=mh_j$, $m\ge1$ and $k\ge j$, we have $R/h_k=mb^{k-j}$ and $R^{-u\alpha}=m^{-u\alpha}b^{u\alpha j}\le b^{u\alpha j}$. If $R>1$, use the global count $|N_k|\le C b^{uk}\le C m^u b^{u(k-j)}$, since then $m>b^j$. This proves \eqref{localnet}. Decompose each inner sum in \eqref{potential} into the shells $m h_j\le d(x,z)<(m+1)h_j$ with integer $m\ge0$. Their exponential factors are at most $e^{-m}$, and the count in the corresponding ball is bounded by \eqref{localnet} with $m+1$. Hence the inner sum is at most
\[
 C_\epsilon e^{\epsilon j}b^{u(k-j)}
       \sum_{m\ge0}e^{-m}(m+1)^u.
\]
Summing the $k$-weights leaves a convergent geometric series with ratio $b^{-(\sigma-u)}$, proving the lemma.
\end{proof}

Define positive point-dependent ratios and scale factors by
\[
 w_j(x)=\frac12\min\left\{1,
       \left(b^{-\gamma}\frac{P_j(x)}{P_{j+1}(x)}\right)^\lambda\right\},
 \qquad a_j(x)=\prod_{i=0}^{j-1}w_i(x),\quad a_0(x)=1 .
\]
By \eqref{potentialcomp}, with $\tau=\tfrac12b^{-\lambda(\sigma+\gamma)}$,
\begin{equation}\label{pointscale}
 \tau\le w_j(x)\le\tfrac12,\qquad
 |\log a_j(x)-\log a_j(y)|\le3\lambda d(x,y)/h_j.
\end{equation}
Indeed the logarithm of the minimum in $w_i$ is the minimum of zero and an expression whose Lipschitz constant is at most
$\lambda(h_i^{-1}+h_{i+1}^{-1})$ by \eqref{potentialcomp}. Summing for $i<j$ gives
$\lambda (b+1)(b-1)^{-1} h_j^{-1}\le3\lambda h_j^{-1}$.
On the other hand the minimum is always bounded by its second argument, and telescoping products over an interval of depths gives
\begin{equation}\label{telescoping}
 a_{j+l}(x)\le a_j(x)2^{-l}b^{-\lambda\gamma l}
              \left(P_j(x)/P_{j+l}(x)\right)^\lambda .
\end{equation}
Under the quasi-Assouad hypothesis, Lemma~\ref{localpotential} and $P_{j+l}\ge e^{-1}$ bound the potential ratio in \eqref{telescoping} subexponentially in $j$.

\section{The path metric and the zero-value theorem}\label{sec:path}
For a distinct pair $x,y$ with $h_{i+1}<d(x,y)\le h_i$, define its edge cost to be
$\max(a_i(x),a_i(y))$. The length of a finite point chain is the sum of its edge costs, ignoring consecutive repeated points, and let $\rho(x,y)$ be the infimum of lengths of chains from $x$ to $y$. A priori this defines a pseudometric; a crossing estimate will prove strict positivity.

\begin{lemma}[Crossing a ball]\label{crossing}
If $b$ is sufficiently large depending on $\sigma,\gamma,\lambda$, every finite chain starting at $x$ and ending at an original distance at least $h_j/4$ from $x$ has total cost at least
\[
 c_0 a_j(x),\qquad c_0=\tau e^{-3\lambda}.
\]
\end{lemma}
\begin{proof}
Fix a chain; we prove the bound simultaneously for all of its contiguous subchains by descending induction on $j$. All nonzero edges in the fixed finite chain have some positive minimum length. Consequently for all sufficiently large $j$ an edge of every nontrivial subchain is longer than $h_{j+1}/4$. The first case below proves the estimate at these starting levels and also deals with such an edge at any other level.

Fix a subchain starting at $x$ whose endpoint is at least $h_j/4$ away. Shorten it at the first vertex reaching distance at least $h_j/4$. Every edge start in this shortened chain lies at distance less than $h_j/4$ from $x$. If an edge in the shortened chain has length at least $h_{j+1}/4$, its cost-scale index is at most $j+1$, since for $b>4$ that edge is longer than $h_{j+2}=h_{j+1}/b$. If its first point is $y$, its cost is at least $a_{j+1}(y)\ge\tau a_j(y)$. The second estimate of \eqref{pointscale} gives
\[
 \tau a_j(y)\ge\tau e^{-3\lambda/4}a_j(x)\ge c_0a_j(x).
\]
This completes that case.

Suppose all the edges have length less than $h_{j+1}/4$. Starting from $x$, take the contiguous segment up to the first vertex at distance at least $h_{j+1}/4$ from its starting vertex. Start at this endpoint and repeat; stop when the remaining segment never reaches that distance. Each complete segment has start-to-end displacement between $h_{j+1}/4$ and $h_{j+1}/2$, because its last edge is shorter than $h_{j+1}/4$. Its start and end are both original vertices of the shortened chain. The remaining incomplete segment, if present, ends at distance less than $h_{j+1}/4$ from its start. Therefore the radial distances to $x$ among the starts of complete segments begin at zero, eventually reach at least $h_j/4-3h_{j+1}/4$, and change by less than $h_{j+1}/2$ between successive starts. For $b\ge8$, $h_j/4-3h_{j+1}/4\ge (b/8)h_{j+1}$. Thus for every integer $1\le m\le\lfloor b/8\rfloor$ there is a first start reaching radial distance at least $m h_{j+1}$, say $y_m$, and
\[
 m\le d(x,y_m)/h_{j+1}<m+1/2.
\]
These starts are distinct and each lies within $h_j/4$ of $x$. Their complete segments are disjoint in their edge sets.

We now show that most of these starts have large $w_j$. For any point $z\in X$ write $v_m=d(y_m,z)/h_{j+1}$. The triangle inequality and $b\ge2$ imply
\[
 d(x,z)/h_j\le 1/4+v_m/b\le1/4+v_m/2,
 \quad
 e^{-v_m}\le e^{1/4}e^{-d(x,z)/h_j}e^{-v_m/2}.
\]
Also the reverse triangle inequality and the choice of the radial levels imply
$v_m\ge|m-d(x,z)/h_{j+1}|-1/2$. Thus the geometric tails on each side of $d(x,z)/h_{j+1}$ give
\[
 \sum_m e^{-v_m/2}\le e^{1/4}\sum_{m\in\mathbb Z}e^{-|m-d(x,z)/h_{j+1}|/2}
 \le\frac{2e^{1/4}}{1-e^{-1/2}}.
\] Multiplying by the coefficients in \eqref{potential} and summing proves
\[
 \begin{aligned}
 \sum_m P_{j+1}(y_m)
 &=\sum_{k\ge j+1}b^{-\sigma(k-j-1)}
    \sum_{z\in N_k}\sum_m e^{-d(y_m,z)/h_{j+1}}\\
 &\le C b^\sigma\sum_{k\ge j+1}b^{-\sigma(k-j)}
                   \sum_{z\in N_k}e^{-d(x,z)/h_j}
 \le C b^tP_j(x).
 \end{aligned}
\]
By \eqref{potentialcomp}, every $P_j(y_m)\ge e^{-1/4}P_j(x)$. Hence the number of indices for which
$P_{j+1}(y_m)>b^{-\gamma}P_j(y_m)$ is at most $C e^{1/4}b^{\sigma+\gamma}$. Since $\sigma+\gamma<1$, fix $b$ large enough that $\lfloor b/8\rfloor-Ce^{1/4}b^{\sigma+\gamma}\ge b/16$, and also
$(b/32)e^{-3\lambda}\ge1$. For such a start $w_j(y_m)=1/2$.

Each complete segment starting at one of these points ends at original distance at least $h_{j+1}/4$ from its own start, so by the level-$j+1$ induction assertion its cost is at least $c_0a_{j+1}(y_m)$. Summing those costs, using \eqref{pointscale} and $w_j(y_m)=1/2$, gives
\[
 \text{total cost}\ge
 c_0\frac{b}{16}\frac12 e^{-3\lambda}a_j(x)
 \ge c_0 a_j(x).
\]
The lower stages now follow by induction. Since the original chain was arbitrary, the asserted estimate holds for all finite chains.
\end{proof}

For a fixed pair with $h_{j+1}<d(x,y)\le h_j$, the direct edge gives the upper bound in the following comparison, and Lemma~\ref{crossing} at depth $j+1$ gives the lower bound on every connecting chain:
\begin{equation}\label{newmetric}
 c_0\tau a_j(x)\le\rho(x,y)\le e^{3\lambda}a_j(x).
\end{equation}
For the upper bound use \eqref{pointscale} since $d(x,y)\le h_j$; for the lower use $a_{j+1}(x)\ge\tau a_j(x)$. This proves positivity and hence shows that $\rho$ is a metric, with symmetry and triangle inequality following by concatenation of chains.

To see quasisymmetry, compare pairs $xy,xz$ at the same base point. Suppose their original scale indices are $i,j$, respectively, and let $v=d(x,y)/d(x,z)$. If $i\ge j$, then
$a_i(x)/a_j(x)\le2^{-(i-j)}\le 2v^{\log_b 2}$, since $v>b^{-(i-j+1)}$. If $i<j$, then
$a_i(x)/a_j(x)\le\tau^{-(j-i)}\le\tau^{-1}v^{\log_b(1/\tau)}$ using $v>b^{j-i-1}$. Consequently \eqref{newmetric} provides the control
\[
 \eta(v)=C\max\{v^{\log_b 2},v^{\log_b(1/\tau)}\}.
\]
This is an increasing homeomorphism after choosing a sufficiently large positive constant. Continuity and inverse continuity follow from \eqref{newmetric} and the uniform bounds $\tau^j\le a_j\le2^{-j}$ as $j\to\infty$. The identity map is therefore a quasisymmetric homeomorphism.

\subsection{Upper box and quasi-Assouad covering bounds}
For any subset of original diameter at most $h_l$, \eqref{telescoping} with $j=0$, the lower bound $P_l\ge e^{-1}$ and the uniform boundedness of $P_0$ give new diameter at most $C b^{-\lambda\gamma l}$. To justify uniform boundedness of $P_0$, sum the global net estimate $|N_k|\le Cb^{uk}$ against $b^{-tk}$. The original space has a cover by at most $C b^{u(l+1)}$ balls of radius $h_{l+1}$, whose diameters are at most $h_l$. It follows that
\[
 \Bdim(X,\rho)\le \frac{u}{\lambda\gamma}.
\]
Letting $\lambda$ tend to infinity proves the upper-box version of the zero-value theorem.

Now also assume $\dim_{\mathrm{qA}}(X,d)<u$. Given $0<R\le1$, choose the first $j$ with $a_j(x)\le R$ (it exists since $a_j(x)\le2^{-j}$). When $R=1$, $j=0$ and $a_0(x)=1$. When $R<1$, $a_{j-1}(x)>R$ and \eqref{pointscale} gives $a_j(x)\ge\tau a_{j-1}(x)>\tau R$ and $R<a_{j-1}(x)\le2^{-(j-1)}$. In both cases
\[
 \tau R\le a_j(x)\le R,\qquad j\le1+\log_2(1/R).
\] The new ball $B_\rho(x,R)$ lies in an original ball $B_d(x,C h_j)$. In fact if $y$ in the new ball is at index $i<j$, \eqref{newmetric} gives
\[
 R\ge c_0\tau a_i(x)\ge c_0\tau\,2^{j-i}a_j(x)
 \ge c_0\tau^2 2^{j-i}R ,
\]
so $j-i$ is uniformly bounded, which implies the desired original radius bound; for $i\ge j$ the bound is direct. Equation \eqref{pointscale} now yields $a_j(y)\le C'R$ for all $y$ in the new ball.

For every $\epsilon>0$, Lemma~\ref{localpotential} and \eqref{telescoping} show that any subset of this new ball of original diameter at most $h_{j+l}$ has new diameter at most
\begin{equation}\label{smallpiece}
 C_\epsilon e^{\epsilon j} R b^{-\lambda\gamma l}.
\end{equation}
Indeed use $P_j(y)\le C_{\epsilon/\lambda}e^{\epsilon j/\lambda}$ and $P_{j+l}(y)\ge e^{-1}$ in \eqref{telescoping}; applying \eqref{newmetric} to pairs at index at least $j+l$ gives the same bound on their new distance. A cover by such subsets requires at most
$C'_\epsilon e^{\epsilon j}b^{ul}$ pieces by \eqref{localnet}, using the centers of $N_{j+l+1}$ whose covering balls meet $B_d(x,C h_j)$. Their radii $h_{j+l+1}$ ensure diameter at most $2h_{j+l+1}\le h_{j+l}$. Each such center is within $(C+1)h_j$ of $x$, so apply \eqref{localnet} with $m=\lceil C+1\rceil$ and $k=j+l+1$, absorbing the fixed $b^u$ into $C'_\epsilon$. Intersect each ball with the new outer ball; each nonempty piece can be covered by a new ball of radius equal to its new diameter.

Take the least nonnegative $l$ for which the right side of \eqref{smallpiece} is at most $r$. For $l>0$, minimality gives the following bound; for $l=0$ it holds after enlarging the constant because $R/r\ge1$. Thus
$b^{ul}\le C b^{u}(e^{\epsilon j}R/r)^{u/(\lambda\gamma)}$ with constants allowed to depend on $\epsilon$ and the fixed parameters. Hence
\[
 N_r(B_\rho(x,R))\le C''_\epsilon
 e^{\epsilon j(1+u/(\lambda\gamma))}
 (R/r)^{u/(\lambda\gamma)} .
\]
For any fixed $\alpha>0$ and $r\le R^{1+\alpha}$ one has
$\log(R/r)\ge\alpha\log(1/R)$. Since $j\le1+\log_2(1/R)$, the extra exponential factor can be bounded by a constant times
$(R/r)^{\epsilon(1+u/(\lambda\gamma))/(\alpha\log2)}$.
Letting $\epsilon\downarrow0$ proves that the upper spectrum of the new space at $1/(1+\alpha)$ is at most $u/(\lambda\gamma)$. Then letting $\alpha\downarrow0$ gives the same bound on its quasi-Assouad dimension. For each arbitrarily large fixed $\lambda$ the preceding construction gives one quasisymmetric image with this bound. Its infimum is zero, establishing Theorem~\ref{gap-main}.

\section{Lower bounds from horizontal rows}\label{sec:rows}
The examples use spaces whose horizontal rows require many small covering pieces even after an arbitrary quasisymmetric change of metric. We first establish this lower bound uniformly for suitable finite grids and their continuous counterparts.

In Sections~\ref{sec:rows}--\ref{sec:pairs}, the standalone $d\ge1$ denotes a dimension parameter, distinct from the original metric notation $d(x,y)$. Fix such a real number $d$. If $d>1$, let $Y$ be the compact space of infinite binary sequences with ultrametric distance $2^{-m/(d-1)}$ between different sequences whose common prefix has length $m$. Equip it with the uniform product measure. If $d=1$, let $Y$ be a singleton. Take
\[
 Z_d=[0,1]\times Y
\]
with the maximum distance and the product of Lebesgue and uniform probability measures. For an integer $l\ge1$, put $h=2^{-l}$ and let $Y_l$ contain precisely one sequence (the zero-tail representative) for each prefix of length $\lceil l(d-1)\rceil$. For $d=1$ again take a singleton. Define the finite grid
\[
 T_{d,l}=\{0,h,\ldots,1\}\times Y_l .
\]
It has the maximum distance induced by $Z_d$ and the product of uniform probabilities on the two coordinate sets.

The masses of balls of radius $0<u\le1$ centered in $Y_l$ are bounded above and below by fixed constants depending only on $d$ times $\max(u,h)^{d-1}$. To see this, the radius condition requires agreement of the appropriate finite prefix, of length within a constant of $(d-1)\log_2(1/u)$, unless this prefix length exceeds the chosen representative length, in which case the ball contains only its center. Those prefix lengths have probabilities $2^{-m}$, and the single-point mass is comparable to $h^{d-1}$ because the chosen length is $\lceil l(d-1)\rceil$. In the interval grid the mass of such a ball is comparable to $\max(u,h)$ by counting grid points, also at interval endpoints. Consequently the product ball mass in $T_{d,l}$ is comparable to $\max(u,h)^d$. In $Y$ and $Z_d$ the same estimates hold with $h=0$ by the prefix and interval-length computations. These bounds are valid for open or closed balls up to dimensional factors.

In particular $\dim_{\mathrm A}Z_d=d$, where the ordinary Assouad dimension uses all scales $0<r<R\le1$. For its upper bound, in a radius-$R$ ball take a maximal $r$-separated set. The disjoint balls of radius $r/3$ centered at these points have masses bounded below by $c_dr^d$, while their union lies in a radius-$(R+r/3)$ ball of mass at most $C_dR^d$. Thus the cardinality is $O_d((R/r)^d)$. The lower bound follows from the global mass comparison. All subsets of $Z_d$, in particular the finite grids, have the same uniform Assouad upper bound: a separated collection in a subset is separated in $Z_d$, where the preceding counting proof applies.

\begin{lemma}[Row estimate]\label{row}
Fix a quasisymmetry control $\eta$ and $d\ge1$. Let $f$ be an $\eta$-quasisymmetric image of $T_{d,l}$, of diameter $D$. There exist constants $c=c(d,\eta)>0$, $C=C(d,\eta)>0$ and $\beta=\beta(\eta)>0$ such that whenever
\[
 C D h^\beta\le r<D,
\]
the image contains an $r$-separated set of cardinality at least $c(D/r)^d$. For a quasisymmetric image of $Z_d$ the same estimate holds at every $0<r<D$.
\end{lemma}
\begin{proof}
A horizontal row is the interval or interval grid with second coordinate fixed. Its two endpoints have original distance one, the diameter of the whole space. If $x,y$ are these endpoints, quasisymmetry at $x$ gives $d_Y(f(x),f(z))\le\eta(1)d_Y(f(x),f(y))$ for every $z$ distinct from the endpoints, and the triangle inequality therefore gives
$d_Y(f(x),f(y))\ge c_\eta D$, where $c_\eta=(1+2\eta(1))^{-1}$. Indeed any pair away from the endpoints has image distance at most $2\eta(1)d_Y(f(x),f(y))$ via $f(x)$; if one or both are endpoints the bound with $1+2\eta(1)$ covers those cases as well.

For the discrete row, its adjacent image spacings are at most $C_\eta D h^\beta$. Fix a grid point and choose a direction along the row in which the distance to the row endpoint is at least $1/2$. Choose an integer $K>1$ with $\eta(1/K)<1/2$. The distances $h,Kh,K^2h,\ldots,K^q h$ from the fixed grid point in that direction are attained as long as $K^q h\le1/2$. Comparing successively to the next point gives an image distance at spacing $h$ at most $2^{-q}D$. A point at spacing $h$ in the other direction, if present, has image distance at most $\eta(1)$ times this bound. For the largest such $q$, $2^{-q}\le C_K h^{\log_K2}$, proving the claim (and boundedly many coarse values of $h$ are absorbed into the constant). In the continuous row, uniform continuity of $f$ on the compact row permits subdivision into consecutive image steps of size at most any prescribed $r$.

Choose a maximal $r$-separated set of image points, with cardinality $N$, and cover by their closed radius-$r$ balls. Let $u_i$ be the original diameter of the preimage of the $i$-th such ball, and let $v_i=\max(u_i,h)$ in the finite case and $v_i=u_i$ in the continuous case. We prove the two inequalities
\begin{equation}\label{rowtwo}
 \sum_{i=1}^N v_i^d\le C_{d,\eta},
 \qquad
 \sum_{i=1}^N v_i^{d-1}\ge c_{d,\eta}D/r .
\end{equation}
For the first, write $x_i$ for the original center. If $u_i>0$, there is a point $z_i$ in the preimage piece at distance at least $u_i/3$ from $x_i$, by the triangle inequality and the definition of diameter. For any point $y$ at original distance $<\epsilon u_i$ from $x_i$, its ratio to the distance to $z_i$ is $<3\epsilon$. Choosing $\epsilon>0$ with $\eta(3\epsilon)<1/3$ puts all such points into the image ball of radius $r/3$ about $f(x_i)$, since $d_Y(f(x_i),f(z_i))\le r$. Those image balls are disjoint for distinct centers. The original balls around $x_i$ thus have disjoint preimages and probability mass at least $c_{d,\eta}v_i^d$, by the ball estimates. If $u_i=0$ in the finite case use its center point with probability comparable to $h^d$. In the continuous case there are no isolated points because of the interval factor, and continuity of $f$ and $r>0$ ensure $u_i>0$. Summing all these disjoint masses proves the first inequality.

For the second, follow any horizontal row from one endpoint to the other through steps of image size at most $r$, justified above by the assumed lower bound on $r$ in the finite case or a fine continuous subdivision. For every visited row point choose a covering ball containing it. Consecutive chosen ball centers have distance at most $3r$. Deleting loops in the resulting center sequence preserves adjacency and endpoints (the adjacency is the edge joining centers of distance at most $3r$), so the distance between row endpoints is at most $2r+3r$ times the number of distinct centers used. Since that endpoint distance is at least $c_\eta D$, each row intersects at least $c'_{\eta}D/r$ different preimage pieces, adjusting the constant for coarse $r$.

A preimage piece of diameter $u_i$ projects to a subset of $Y_l$ or $Y$ of diameter at most $u_i$. The probability mass of row parameters in that projection is at most $C_d v_i^{d-1}$ by the transverse ball estimate; each preimage is closed by continuity of $f$ and the closed covering balls, and hence compact in the compact domain (finite in the discrete case). Its transverse projection is compact by continuity and is measurable. Integrate the number of pieces intersecting each row over the transverse probability space to obtain the second inequality of \eqref{rowtwo}. For $d>1$, H\"older's inequality gives
\[
 \sum_i v_i^{d-1}
 \le\left(\sum_i v_i^d\right)^{(d-1)/d}N^{1/d}.
\]
Combining the two estimates gives $N\ge c(D/r)^d$. For $d=1$ the second estimate itself gives this conclusion. This proves the lemma.
\end{proof}

\begin{corollary}[Nonuniform rows]\label{row-nonuniform}
Let $E\subset\mathbb R$ be a finite ordered grid of span one whose adjacent spacings belong to $[c_1h,C_1h]$, for fixed $c_1,C_1>0$. For an $\eta$-quasisymmetric image of diameter $D$, there are constants $c,C,\beta>0$ depending only on $c_1,C_1,\eta$ such that every $CDh^\beta\le r<D$ admits an $r$-separated subset of cardinality at least $cD/r$.
\end{corollary}
\begin{proof}
At a grid point choose the side of span at least $1/2$. For each $K^j h\le1/2$ choose the first point on this side at distance at least $K^j h$; such a point exists and its distance is at most $K^j h+C_1 h$. Fix the integer $K$ larger than $2C_1+2$ and with $\eta(2/K)<1/2$. From an adjacent point on that side to the first chosen point at distance at least $Kh$, the distance ratio is at most $C_1/K$, giving the required fixed initial comparison. For successive levels $j\ge1$, the ratio is at most $(K^j+C_1)/K^{j+1}\le2/K$, so iterating the ratio inequality bounds the image spacing by $C D h^{\log_K2}$. If the adjacent point is on the other side, compare it first to the adjacent point on the longer side using $\eta(C_1/c_1)$. The finitely bounded coarse mesh range $Kh>1/2$ is absorbed by enlarging $C$. The endpoints have original distance one, so the endpoint comparison and center-chain argument in Lemma~\ref{row} give at least $cD/r$ separated points under the stated radius condition.
\end{proof}

\section{Realization of the endpoint pairs}\label{sec:pairs}
We first record two dimension comparisons valid for any totally bounded space. The upper box dimension is no larger than any upper Assouad spectrum, by applying \eqref{spectrum} to finitely many balls of a fixed positive outer radius. Conversely,
\begin{equation}\label{boxspectrum}
 \dim_{\mathrm A}^\theta X\le\frac{\Bdim X}{1-\theta}.
\end{equation}
Indeed if $s>\Bdim X$, the global covering number is at most $C_s r^{-s}$. Since $r\le R^{1/\theta}$ implies $R/r\ge r^{-(1-\theta)}$, this bounds each local covering by $C_s (R/r)^{s/(1-\theta)}$. Let $s$ decrease to the upper box dimension.

Combining the first comparison with the conformal infima gives $\operatorname{Cdim}_{\mathrm B}X\le\Lend(X)$. If $\Lend(X)<1$, there is a quasisymmetric image with upper box dimension less than one. By Kovalev's upper-box zero-value theorem \cite{Kov,FT} (also proved in Section~\ref{sec:path}), further quasisymmetric images have arbitrarily small upper box dimension. Equation \eqref{boxspectrum} then gives zero conformal spectrum at each fixed $\theta$, so $\Lend(X)=0$. Theorem~\ref{gap-main} excludes $0<\Qend(X)<1$: if the conformal infimum is less than one, choose a quasisymmetric image whose original quasi-Assouad dimension is less than one and apply that theorem to it. The inequalities $0\le\Lend\le\Qend$ are automatic. This establishes the necessary restrictions in Theorem~\ref{pairs-main}.

\subsection{Equal positive endpoints}
Lemma~\ref{row} on the continuous product shows that every quasisymmetric image of $Z_d$ has upper box dimension at least $d$: for all sufficiently small $r$ it has at least $c(D/r)^d$ separated points, and balls of radius $r/3$ can contain at most one. The original metric has Assouad dimension $d$. Thus all conformal spectra and the conformal quasi-Assouad dimension equal $d$, so $Z_d$ realizes $(d,d)$ for any real $d\ge1$.

\subsection{Finite blocks with a zero left endpoint}\label{subsec:blocks}
Fix real $d\ge1$. Define a space $X_d$ consisting of a point $o$ and, for every integer $i\ge1$, a disjoint block which is a copy of $T_{d,i}$. Let $R_i=2^{-i}$; scale the internal metric of the block by $R_i$, set each of its distances to $o$ equal to $R_i$, and set distances between points in different blocks to $\max(R_i,R_j)$. This is a metric: each block has diameter $R_i$, and the inter-block formula satisfies the triangle inequality, including triangles with two points in one block. It is compact since the blocks are finite and all their points approach $o$ uniformly as $i\to\infty$.

The space has Assouad dimension at most $d$. A radius-$R$ ball meeting a block of side scale $R_i>R$ lies entirely in that block, which has the uniform Assouad upper bound proved above. Otherwise every block met has scale at most $R$. Those with $r<R_i\le R$ require at most $C_d(R_i/r)^d$ covering balls, whose sum is at most $C'_d(R/r)^d$ by the geometric progression of scales. The remaining blocks of scale at most $r$, together with $o$, have diameter at most $r$ and fit in one ball. Thus the upper bound holds uniformly; in particular the space is doubling.

For $a\ge1$, let $X_d^{(a)}$ be the space defined by replacing every $R_i$ by $R_i^a$, leaving the unscaled internal grids unchanged. The canonical correspondence is quasisymmetric with control $\max(t,t^a)$: at a base point, comparing two distances to points in its same block leaves their ratio unchanged, while comparing two distances outside its block raises the ratio to the $a$-th power. In a mixed comparison, if the numerator is the inside distance $v\le R_i$ and the denominator is an outside distance $w\ge R_i$, the new ratio is
\[
 (v/w)(R_i/w)^{a-1},
\]
which lies between $(v/w)^a$ and $v/w$ because $v/w\le R_i/w\le1$. The reverse mixed comparison follows by taking reciprocals. The base point $o$ uses only outside distances. This proves the control.

The block cardinality is at most $C_d 2^{di}$ by the product definition. For a small fine radius $r$, the transformed blocks with $R_i^a>r$ have indices $i<\log_2(1/r)/a$, and their total number of points is $O_d(r^{-d/a})$ by geometric summation. The tail fits in one ball, so $\Bdim X_d^{(a)}\le d/a$. By \eqref{boxspectrum}, making $a$ arbitrarily large shows that the conformal spectrum at each fixed $\theta$ is zero, giving $\Lend(X_d)=0$.

For the quasi-Assouad lower bound, consider any quasisymmetric image $f$ of $X_d$ with control $\eta$. Write $D_i$ for the image diameter of block $i$ and choose a point $x_i$ of that block. The original distance to $o$ equals $R_i$, and all same-block distances are at most $R_i$. Quasisymmetry at $x_i$ and the triangle inequality give $D_i\le2\max(1,\eta(1))d_Y(f(x_i),f(o))$. The block has two points at distance $R_i$; at least one of them is at distance at least $R_i/2$ from $x_i$. Comparing the distance to $o$ with this endpoint gives $d_Y(f(x_i),f(o))\le\eta(2)D_i$. The two quantities are thus uniformly comparable. Since the original distances of $x_i,x_{i+1}$ to $o$ have ratio two, quasisymmetry at $o$ gives
\[
 d_Y(f(o),f(x_{i+1}))\ge\eta(2)^{-1}d_Y(f(o),f(x_i)).
\]
Iterating and using comparability yields $D_i\ge c_\eta 2^{-Ai}$ for some fixed $A>0$. Also $D_i\to0$ by continuity at $o$.

Apply Lemma~\ref{row} to block $i$ with its normalized mesh $h=2^{-i}$. For sufficiently large $i$, its image contains at least $c_{d,\eta}(D_i/r_i)^d$ many separated points at
$r_i=D_i 2^{-\beta i/2}$, which satisfies $r_i\ge CD_i h^\beta$. An outer ball about any point of that block of radius $2D_i$ contains the entire block. Choose a fixed small $\alpha>0$ with $A\alpha<\beta/2$. Then
\[
 r_i/3\le (2D_i)^{1+\alpha}
\]
for all sufficiently large $i$ because $D_i^\alpha\ge c\,2^{-A\alpha i}$. The separated points give
\[
 N_{r_i/3}(B(f(x_i),2D_i))\ge c(D_i/r_i)^d.
\]
Since $D_i/r_i=2^{\beta i/2}\to\infty$, no exponent strictly below $d$ can hold in the spectrum at $1/(1+\alpha)$. In particular the quasi-Assouad dimension of this arbitrary image is at least $d$. The original Assouad upper bound gives the reverse bound, and hence $X_d$ realizes $(0,d)$.

\subsection{A counterexample on the real line}
For the actual reciprocal sequence $X_0=\{0\}\cup\{1/j:j\ge1\}$, take the map $x\mapsto x^a$ for $a\ge1$. On $[0,1]$ it is quasisymmetric: for nonnegative $x,y$,
\[
 |x-y|\max(x,y)^{a-1}
 \le |x^a-y^a|\le a|x-y|\max(x,y)^{a-1}.
\]
This follows by scaling the larger argument to one and using $1-t\le1-t^a\le a(1-t)$ for $0\le t\le1$. For the ratio of two distances the quotient of the two maxima is at most $1+|x-y|/|x-z|$ by the triangle inequality and the fact that $\max(x,z)\ge|x-z|$. Thus the control $a t(1+t)^{a-1}$ suffices. The transformed sequence has upper box dimension at most $1/(1+a)$: retain separately the first $J=\lceil r^{-1/(1+a)}\rceil$ points, while the remaining points are in an interval of length at most $J^{-a}$ and require $O(1+J^{-a}/r)=O(r^{-1/(1+a)})$ balls. Equation \eqref{boxspectrum} gives $\Lend(X_0)=0$.

Fix an arbitrary quasisymmetric image of $X_0$. The row consisting of points with $2^i\le j\le2^{i+1}$ has original span $2^{-i-1}$; after normalization to span one the adjacent spacing is $2^{i+1}/[j(j+1)]\in[2^{-i-1},2^{-i+1}]$ for $2^i\le j<2^{i+1}$. Corollary~\ref{row-nonuniform} applies with $h=2^{-i}$, $c_1=1/2$, and $C_1=2$. Let $D_i$ be that image row diameter. The distances to the limit point zero of the endpoint $2^{-i}$ and within the row to $2^{-i-1}$ differ exactly by a factor of two, so their image distances are comparable by quasisymmetry. It follows that $D_i$ is comparable to the image distance of $2^{-i}$ to zero, with upper comparison by comparing every row point to the endpoint. Comparing consecutive such distances at zero gives $D_i\ge c2^{-Ai}$ as above, and continuity gives $D_i\to0$. With $r_i=D_i2^{-\beta i/2}$ Corollary~\ref{row-nonuniform} gives $cD_i/r_i$ separated points in the image row. The same fixed-power test just proved gives image quasi-Assouad dimension at least one. The original line metric has Assouad dimension at most one by the elementary interval covering bound. Thus $\Qend(X_0)=1$ as asserted.

\subsection{Infinite endpoints and arbitrary finite pairs}
To realize $(0,\infty)$, use the same shrinking-block metric, but set $d_i=1+\nu_2(i)$ where $\nu_2(i)$ is the exponent of two in the positive integer $i$, and take block $i$ to be $T_{d_i,\lfloor i/d_i\rfloor}$. Each positive integer $d$ occurs as $d_i$ infinitely often, and $1\le d_i\le i$. Its block count is at most
$2^{1+d_i\lfloor i/d_i\rfloor}\le2^{i+1}$ (here $d_i$ is integer, so the transverse prefix length is exactly $(d_i-1)\lfloor i/d_i\rfloor$). Compactness and the same power transformation and cardinality argument show $\Lend=0$. For any fixed quasisymmetric image and each fixed positive integer $d$, consider the subsequence $d_i=d$. The diameter lower bound $D_i\ge c2^{-Ai}$ was independent of the block dimension. The row estimate now applies with mesh $2^{-\lfloor i/d\rfloor}$, yielding separated points at
$r_i=D_i 2^{-\beta\lfloor i/d\rfloor/2}$.
Taking $\alpha>0$ with $A\alpha<\beta/(2d)$ gives the same fixed-power test, proving that the quasi-Assouad dimension of that image is at least $d$. Since this holds for every positive integer $d$, its quasi-Assouad dimension is infinite. Thus so is the conformal infimum.

For $1\le a\le d$ with $a<\infty$, form the disjoint union of $Z_a$ and the constructed $(0,d)$ example, using the preceding infinite construction if $d=\infty$, and put the distance between the two pieces equal to two. Both pieces have diameter at most one, so this defines a compact metric space. Every quasisymmetric image restricts to quasisymmetric images of both pieces, and monotonicity under restriction gives $\Lend\ge a$ and $\Qend\ge d$. To see the matching left upper bound, on $Z_a$ leave the identity metric and on the other piece use the power transformation above. The combined correspondence is quasisymmetric: within each piece it has the previous control, cross-piece distances are fixed at two, and on the transformed piece an original absolute distance $t\le1$ lies between its new upper bound $t$ and lower bound $t^p$ for the chosen power $p\ge1$. For an internal distance compared to a cross-piece distance, or vice versa, these inequalities give a control of the form $C_p\max(t,t^p)$, while comparisons of two cross distances have ratio one. Thus all cases have a common control.

Each upper spectrum on a finite separated union is the maximum of those on the two parts. This follows by restriction for the lower bound; for the upper bound, at small enough outer radius the ball meets only one part, while for outer radii bounded below a finite cover of each part by balls of a fixed outer radius suffices. Any fixed smaller fine radius then satisfies the required scale condition for those balls. The same maximum rule holds for the quasi-Assouad dimension by passing to the endpoint. The unchanged $Z_a$ has spectrum $a$, and the transformed other piece has arbitrarily small upper box dimension, so \eqref{boxspectrum} makes its fixed spectrum arbitrarily small. Hence the left conformal endpoint is at most $a$. For finite $d$ the original metric has Assouad dimension at most $\max(a,d)=d$ by the separated-union and block bounds, giving the right upper bound. For $d=\infty$ the lower bound already suffices.

The pair $(\infty,\infty)$ is realized by attaching scaled copies of $Z_i$, $i=1,2,\ldots$, to one point with the shrinking-block metric of Section~\ref{subsec:blocks}. This is compact by the same argument, using compactness of each block. Restriction of any quasisymmetric image to block $i$ gives conformal spectrum at least $i$ for every parameter, so both endpoints are infinite. The pair $(0,0)$ is realized by a singleton. Every pair of finite endpoints is realized by a compact doubling space: the singleton, $Z_a$, the block spaces $X_d$ for finite $d$, and their finite separated unions have finite Assouad dimension. This completes Theorem~\ref{pairs-main}.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}